\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\intt}{\operatorname{int}}
\newcommand{\relint}{\operatorname{relint}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\LT}{\mathsf{L}}
\usepackage{tikz}

\newcommand{\lin}{\operatorname{span}}

\newcommand{\Pos}{\mathcal{P}}
\newcommand{\Dec}{\mathsf D}
\newcommand{\NI}{\mathsf N}
\newcommand{\Inv}{\mathsf R}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Ext}{\mathcal E}
\newcommand{\EF}{\widehat E}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\HS}{\mathcal H}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={From Pairwise Decoding to Purification and Quantum Theory},pdfsubject={Common records, information without disturbance, and finite quantum instruments},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries From Pairwise Decoding to Purification\\[.15em] and Quantum Theory}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
A laboratory keeps a system in a prescribed state. Can two requested extensions of that state always be decoded, as alternatives, from a common record on a copy? We show that this question leads to purification without assuming the existence of any pure extension. We work in finite-dimensional causal operational theories with local equivalence of channels. Assume that a binary refinement of the identity reveals no information and that every channel mapping a state space onto itself has a physical inverse. It suffices to test two extensions on copies, with one binary label allowed on the second request. Any record maximizing a correlation determinant serves every such request at the given marginal. A refinement argument forces this record to be pure. If the test holds on a patch of internal states of each system, including composites, it characterizes complex quantum theory with all finite instruments. A countable family of marginals approaching one internal state in independent directions also suffices. For a simplex with $N>1$ vertices we also prove a sharp lower bound of $N+1$ real dimensions for a fixed register type supporting universal records throughout the interior.
\end{abstract}

\section{Introduction}

Fix the state of a system held by Alice. Bob would like to keep a record from which he can later produce correlations with Alice's system. One request might specify a joint state. A second might specify a random choice between two joint states, together with a readable label identifying the choice. The requests agree on Alice's state after forgetting any label. Bob is told both requests when he prepares the record. He chooses which one to decode before using it.

There are two apparent obstacles to obtaining purification from this task. The record can depend on the pair, so success for every pair need not provide one record for all requests. Even a record that always works could be a classical mixture. The first obstacle is resolved by limiting Bob's memory to one copy and using the volume contraction of a channel. The second is resolved by asking the record to reveal a decomposition of itself.

\paragraph{Extensions and faithfulness.}
Chiribella's universal extension principle \cite[Definition~13 and Principle~3]{universal} permits a successful branch on an auxiliary of unrestricted type. Purification gives deterministic generation \cite[Proposition~4]{universal}. Winczewski et al.\ \cite[Definition~12 and Proposition~13]{complete} consider the existence of a generating extension for every state. The order by processing on the side system is also the order underlying one-sided complete dilations for preparations \cite[Definition~2.3.1]{hl}. Existence of a decoder, uniqueness modulo a dilation and uniqueness as a map are distinguished in \cite[Definition~4.7 and Example~4.8]{fritz}. Our initial requirement concerns only pairs, with a fixed type of memory and restricted outputs.

D'Ariano \cite[Theorem~2]{faith} relates preparational faithfulness on identical systems to dynamical faithfulness, cone isomorphisms and the correspondence of atomic transformations with pure states. Under purification, Chiribella, D'Ariano and Perinotti \cite[Theorem~17]{cdp} obtain a correspondence of whole tests with preparation tests using a pure dynamically faithful state. We first derive such a correspondence for binary instruments on a copy, with the branch weights fixed, and use it to prove purity. The last step uses the connection between no information without disturbance and atomicity of the identity \cite[Theorem~1]{info}.

\paragraph{Selecting one record.}
A maximal element of a resource preorder need not dominate all others. General existence results often use closed upper sets \cite[Theorem~1]{maximal}. Here the actual channels need not form a closed set. We optimize over a compact set of states with fixed marginal. Equality in the volume bound on a decoder converts pairwise availability into a greatest element for the self-extensions. Related determinant bounds hold for positive trace-preserving matrix maps \cite[Theorem~2]{wolf}. Nakahira \cite[Propositions~9 and~52]{nakahira} maximizes a determinant over normalized cone automorphisms in a proof of homogeneity. Our optimization variable is a bipartite state, before any homogeneity has been established.

\paragraph{Reconstruction.}
Universal uniform steering with an equal-dimensional steering system implies homogeneity for irreducible state spaces \cite{bgw,buw}, with the dimension condition made precise in \cite[Theorem~51]{buw}. Surace \cite[Supplement~S3, Theorem~2 and main Proposition~1]{surace} uses a common source with equal marginals and two-way ensemble steering at every interior state. With local tomography his assumptions give complex matrix state spaces with possible sectors. Here one side decodes joint states, the second marginal is free and the tested set can be countable. These are different requirements.

Nakahira \cite{nakahira} starts from local equivalence and purification principles. The reconstruction in \cite{qr1} assumes existence of purifications and compares ordered pairs of pure states on doubled systems. We use its geometric classification and product coordinates. The new input to that classification is a transitive group obtained from records at the tested marginals. Neither existence of purifications nor transitivity on pure states is assumed.

\section{Operational setting and main result}\label{sec:setup}

\subsection{Systems, states and instruments}
We use the finite-dimensional causal operational framework of \cite{nakahira,qr1}. A system $A$ has a finite-dimensional real space $V_A$, a closed pointed generating state cone $C_A$ and a deterministic effect $u_A$, strictly positive on nonzero elements of $C_A$. Write
\[
 n_A=\dim_{\R} V_A,\qquad
 \Omega_A=\{x\in C_A:u_A(x)=1\},\qquad
 \Omega_A^\circ=\relint\Omega_A .
\]
The nonempty compact convex base $\Omega_A$ consists of the available normalized preparations. Pure states are its extreme points. Internal states are the elements of $\Omega_A^\circ$. We write $x\le y$ when $y-x\in C_A$. The order on functionals is that of the mathematical dual cone $C_A^*$. States and physical effects separate one another.

There is a trivial system, and all finite composites are allowed with reversible exchange and reassociation. These channels take products to the corresponding reordered or regrouped products and carry the full state cones onto one another. The unit is unique and $u_{AB}=u_A\otimes u_B$. Independent experiments have product probabilities. Finite circuits admit parallel and sequential composition, randomization with arbitrary finite probability distributions, classical control of later tests, discarding and coarse-graining. Some system $F$ has two normalized preparations $f_0,f_1$ distinguished with certainty by a binary measurement. Products of $F$ supply any finite set of distinguishable flags.

An instrument is a jointly available finite list of events summing to a deterministic transformation, called a channel. A measurement has trivial output. Any physical effect can be treated as one outcome of a binary measurement by merging the remaining outcomes. Events act affinely on normalized preparations and extend linearly to their spans. We identify events that agree operationally in all circuits. Uniqueness of an instrument means uniqueness of its ordered list of events. No closure of physical instruments or unrestricted choice of effects is presumed.

\begin{description}
\item[$\LT$] Channels agreeing on all isolated input states and output effects agree in every experiment with a reference.
\end{description}

Under $\LT$ we may use
\begin{equation}\label{eq:tensor}
      V_{AB}=V_A\otimes V_B,\qquad
      (\id_A\otimes T)(x\otimes y)=x\otimes Ty
\end{equation}
with the usual linear action of events \cite[Lemmas~2--3]{qr1}. To recall the argument, take a normalized basis $p_i$ with dual rows $b_i$. On isolated inputs the identity is $p_1u_A+\sum_{i>1}(p_i-p_1)b_i$. The rows $b_i$ are real combinations of binary effects. For each such effect $e$, $(p_i-p_1)e$ is a difference of two measure-and-prepare channels. Moving negative terms to the other side gives an equality of positive combinations of channels with equal total weights. After normalization, $\LT$ extends this equality to references. Applying the expansion to a joint state gives product spanning, while product effects give linear independence of the product basis. A joint state with a pure marginal is a product, since every conditional on that side lies on the ray of the marginal. In particular products of pure states are pure.

\subsection{The two requests}

Write $z_A=(\id_A\otimes u_C)z$ for the first marginal of a state on $AC$. A record for $\rho$ with side system $C$ is an element of
\[
              \Ext_\rho(C)=\{z\in C_{AC}:z_A=\rho\}.
\]
In $\Ext_\rho(A)$ the side system is a second copy of $A$. Every operation in a decoding acts on the side system alone. A pure record is a purification.

On each system fix a nonempty set $D_A\subseteq\Omega_A^\circ$. The following conditions refer to actual tests.
\begin{description}
\item[$\Dec$] For $\rho\in D_A$, choose any $\sigma\in\Ext_\rho(A)$ and any two positive vectors $z_0,z_1\in C_{AA}$ with $z_0+z_1\in\Ext_\rho(A)$. There are $\omega\in\Ext_\rho(A)$, a channel $T:A\to A$ and a binary instrument $(B_0,B_1):A\to A$ such that
\begin{equation}\label{eq:decode}
       (\id_A\otimes T)\omega=\sigma,\qquad
       (\id_A\otimes B_i)\omega=z_i\quad(i=0,1).
\end{equation}
The alternatives are $T$ and the whole instrument $(B_0,B_1)$. A zero branch is permitted.
\item[$\NI$] Whenever a binary instrument $(R_0,R_1)$ on $A$ satisfies $R_0+R_1=\id_A$, each probability $u_AR_i(x)$ is constant on $\Omega_A$.
\item[$\Inv$] If a channel $T:A\to A$ satisfies $T\Omega_A=\Omega_A$, its linear inverse is a physical channel.
\end{description}

Condition $\Dec$ allows the record $\omega$ and both decoders to depend on the requests. The second request is equivalent to the single labelled extension
\begin{equation}\label{eq:tag}
                        z_0\otimes f_0+z_1\otimes f_1 .
\end{equation}
One can append a flag after an instrument or recover the instrument by reading the flag. Only states of the form \eqref{eq:tag} are needed as targets on $AAF$. In particular the first request and the average of the second can be different states on $AA$.

\subsection{How many marginals are needed?}

The basic coverage condition is that $\overline{D_A}$ contain a nonempty relatively open subset of $\Omega_A^\circ$. We also use the following weaker condition. Fix any norm on $V_A$. For $n_A>1$ suppose that at some $r\in\Omega_A^\circ$ there are $n_A-1$ sequences of pairs of distinct points $x_{j,m},y_{j,m}\in D_A$ such that
\begin{equation}\label{eq:chord}
 x_{j,m},\,y_{j,m}\longrightarrow r,\qquad
 \frac{x_{j,m}-y_{j,m}}{\|x_{j,m}-y_{j,m}\|}
           \longrightarrow v_j,\qquad
 \lin\{v_j:1\le j<n_A\}=\ker u_A .
\end{equation}
For $n_A=1$ nonemptiness suffices. An open patch in the closure gives \eqref{eq:chord} by approximating $r$ and $r+t v_j$ to error $o(t)$ as $t\downarrow0$. The countable set consisting of $r$ and $r+v_j/m$ for all sufficiently large $m$ also works. Its closure has empty interior when $n_A>1$. The count is per system and concerns marginals alone. At each such point all the indicated pairs of requests are tested.

\begin{theorem}[Reconstruction from pairwise decoding]\label{th:main}
Assume $\LT$ and choose $D_A$ satisfying \eqref{eq:chord} on every system, including composites. The following are equivalent.
\begin{enumerate}
\item The theory satisfies $\Dec$, $\NI$ and $\Inv$.
\item The given systems have compatible complex quantum state spaces and all finite quantum instruments are physically available.
\end{enumerate}
When these conditions hold, at each tested marginal every record on a copy that maximizes the absolute correlation determinant is pure and generates every extension by an actual channel on its side.
\end{theorem}

Here compatibility means simultaneous real order isomorphisms of the state spaces with full Hermitian matrix spaces, with trace as unit and the usual complex tensor products up to unitary changes of coordinates. The available matrix sizes need not include every integer. Instruments in these coordinates are precisely the lists of completely positive maps with trace-preserving sum, including their specified branch probabilities.

The theorem applies in particular if one requires a common record on a copy for an arbitrary pair $\sigma\in\Ext_\rho(A)$, $\tau\in\Ext_\rho(C)$ with arbitrary $C$, both decoded by channels. Indeed one may set $C=AF$ and use \eqref{eq:tag}. Section~\ref{sec:finish} proves that this apparently stronger property then holds at every marginal, including the boundary.

\section{Choosing a pure record before knowing the request}\label{sec:select}

Fix one internal marginal $\rho$ of a single system $A$. For a record $\eta$ on $AB$ define its correlation map
\[
          L_\eta:V_B^*\longrightarrow V_A,\qquad
          L_\eta b=(\id_A\otimes b)\eta .
\]
For any linear map $M:V_B\to V_C$ one has
\begin{equation}\label{eq:corr}
        L_{(\id_A\otimes M)\eta}=L_\eta M^*,\qquad
        L_\eta u_B=\rho .
\end{equation}
We fix bases to take the determinant when $B=A$. A change of bases multiplies all absolute determinants by the same positive constant. In local functional bases starting with the units, the correlation matrix and its determinant take the form
\[
        \begin{pmatrix}1&b^{\mathsf T}\\ a&D\end{pmatrix},
        \qquad \det L_\eta=\det(D-ab^{\mathsf T}).
\]
Here $a,b$ are marginal coordinates. This is the covariance determinant of \cite[Section~2.2]{qr15}, there compared along a reversible orbit. Related quantum quantities include the two-qudit correlation determinant in \cite[Eq.~(8)]{obesity} and determinants of probes for process tomography \cite{bao}. Here maximization is over the full fixed-marginal fibre.

\begin{lemma}[A maximum of full rank]\label{lem:max}
The compact set $\Ext_\rho(A)$ contains a record with invertible correlation map. Consequently
\begin{equation}\label{eq:max}
                     \Delta(\rho)=\max_{\eta\in\Ext_\rho(A)}
                                      |\det L_\eta|>0 .
\end{equation}
For any record $\eta$ attaining this maximum and any system $C$ the map
\begin{equation}\label{eq:J}
   J_{\eta,C}:\operatorname{Hom}_{\R}(V_A,V_C)\longrightarrow V_{AC},
   \qquad M\longmapsto(\id_A\otimes M)\eta
\end{equation}
is a linear isomorphism.
\end{lemma}
\begin{proof}
Write $n=n_A$. Take a small simplex of $n$ affinely independent normalized states $p_i$ with barycentre $\rho$. This is possible by internality, with a single point if $n=1$. Choose another normalized basis $q_i$ of $V_A$. The state $n^{-1}\sum_i p_i\otimes q_i$ has marginal $\rho$. Its correlation map sends the dual basis of the $q_i$ to $p_i/n$. Compactness follows from the fixed marginal constraint on $\Omega_{AA}$. Equations~\eqref{eq:tensor} and~\eqref{eq:corr} now give the isomorphism.
\end{proof}

\begin{lemma}[The equality case for a decoder]\label{lem:volume}
If $\eta$ attains \eqref{eq:max} and $(\id_A\otimes T)\omega=\eta$ for some $\omega\in\Ext_\rho(A)$ and channel $T:A\to A$, then $\omega$ also attains \eqref{eq:max} and $T\Omega_A=\Omega_A$.
\end{lemma}
\begin{proof}
Since $u_AT=u_A$, the quotient action of $T$ on $V_A/\ker u_A$ is the identity. The absolute determinant on $V_A$ therefore equals the volume factor on the normalization hyperplane. A channel maps the base into itself, whence $|\det T|\le1$. A proper compact convex subset of a full-dimensional convex body has strictly smaller volume measured in the affine hull of the body. Indeed the complement contains a relatively open ball about an interior point. For a singleton base the channel is the identity. By \eqref{eq:corr},
\[
   0<\Delta(\rho)=|\det L_\omega|\,|\det T|\le\Delta(\rho).
\]
Both inequalities used in the upper bound are equalities. This proves the claim.
\end{proof}

\begin{proposition}[Selection and purity at one marginal]\label{prop:select}
Assume $\Dec$ at $\rho$ and $\Inv$ on $A$. Let $\eta$ be any maximizer in \eqref{eq:max}. For every pair $z_0,z_1$ in the second request, there is a unique physical binary instrument $(R_0,R_1)$ on $A$ with
\begin{equation}\label{eq:labelled}
                         J_{\eta,A}(R_i)=z_i\quad(i=0,1).
\end{equation}
In particular $\eta$ dominates all of $\Ext_\rho(A)$ by channels. The maximizers form a single orbit under physical reversible channels on the second copy. Moreover, $\eta$ is pure if and only if $\NI$ holds on $A$.
\end{proposition}
\begin{proof}
Use $\eta$ as the first request in \eqref{eq:decode}, keeping it fixed while changing the second request. Lemma~\ref{lem:volume} and $\Inv$ allow the actual inverse of $T$. The required instrument is
\[
                         R_i=B_iT^{-1}.
\]
Indeed $\omega=(\id_A\otimes T^{-1})\eta$, and precomposing the entire instrument preserves its joint availability. Uniqueness follows from \eqref{eq:J}. Forgetting the labels produces any prescribed self-extension. A channel between maximizers is surjective by Lemma~\ref{lem:volume}, and a reversible channel preserves volume.

Suppose $\NI$ holds. Take any positive splitting $\eta=z_0+z_1$ on $AA$. Its first marginal after summation is $\rho$, so \eqref{eq:labelled} applies. Injectivity gives $R_0+R_1=\id_A$. Write $u_AR_i=c_i u_A$. For each normalized pure state $p$,
\[
                         0\le R_i p\le p .
\]
Extremality and the mass of $R_i p$ imply $R_i p=c_i p$. Pure states span $V_A$, so $R_i=c_i\id_A$ and $z_i=c_i\eta$. This is purity. Conversely a binary refinement of the identity splits a pure $\eta$ into multiples of itself. Equation~\eqref{eq:J} forces the corresponding events to be scalar multiples of the identity.
\end{proof}

The proposition uses no other marginal. It also gives a lower bound on the size of a proposed replacement register. If a record on $AB$ can be decoded to a maximizer, \eqref{eq:corr} gives
\begin{equation}\label{eq:rank}
          n_A=\rank L_\eta\le\rank L_\omega\le n_B.
\end{equation}
The equality of dimensions alone does not identify the physical channels of two different system types. We return to this distinction in Section~\ref{sec:size}.

\begin{lemma}[Positive maps from an actual split]\label{lem:conemap}
Let $\Pos(A,C)$ denote the cone generated by physical events from $A$ to $C$. Under the assumptions of Proposition~\ref{prop:select},
\begin{equation}\label{eq:cone}
            J_{\eta,A}\bigl(\Pos(A,A)\bigr)=C_{AA}.
\end{equation}
In particular $\Pos(A,A)$ is closed. A linear map $M$ with $u_AM=u_A$ and $J_{\eta,A}(M)\in C_{AA}$ is a physical channel.
\end{lemma}
\begin{proof}
Adapt the padding argument of \cite[Lemmas~4--5 and Proposition~6]{qr1} to the binary request. For $z\in C_{AA}$ choose $s>0$ small enough that $s z_A\le\rho$ and take $\gamma\in\Omega_A$. Apply \eqref{eq:labelled} to
\begin{equation}\label{eq:pad}
              z_0=s z,\qquad z_1=(\rho-s z_A)\otimes\gamma .
\end{equation}
The first event divided by $s$ maps to $z$. The reverse inclusion follows by parallel composition. Closedness follows by the linear isomorphism. For the last assertion $J_{\eta,A}(M)$ is already an extension of $\rho$, so deterministic generation and uniqueness apply with no rescaling.
\end{proof}

For comparison, \cite[Theorem~1A]{qr8} imposes extremality of the identity ray in the closed cone of rescaled events. Under the assumptions of Lemma~\ref{lem:conemap}, this extremality on $A$ is equivalent to $\NI$ there. Indeed \eqref{eq:cone} is a cone isomorphism carrying $\id_A$ to $\eta$. Apply Proposition~\ref{prop:select}. Without the decoding step, $\NI$ tests only actual binary instruments.

\paragraph{The role of the inverse.}
A surjective channel is an affine automorphism of the compact base. The linear group of base automorphisms is compact, since the images of a normalized basis under both the maps and their inverses are bounded. Simultaneous subsequential limits preserve the closed base and are mutually inverse. For any such $T$ some positive powers tend to the identity. Indeed choose strictly increasing $n_j$ with $T^{n_j}$ convergent and take $n_{2j}-n_j$ as exponents. Thus $T^{-1}$ is a limit of nonnegative powers. This proves $\Inv$ when the channel set is closed. Without $\Inv$ the same argument in \eqref{eq:labelled} gives an instrument in closure. This is insufficient to apply $\NI$ to the limiting list.

In fact, under $\Dec$ at this one marginal, $\Inv$ on $A$ is equivalent to the existence of a maximizer that generates every self-extension by actual channels. Proposition~\ref{prop:select} gives one direction. For the other, take such a maximizer $\eta$ and any surjective channel $T$. Recurrence and closedness of the state fibre give $J_{\eta,A}(T^{-1})\in\Ext_\rho(A)$. By generation this equals $J_{\eta,A}(U)$ for an actual channel $U$. Injectivity gives $U=T^{-1}$.

\section{From a family of records to complex state spaces}\label{sec:orbit}

Put $\Q(A,C)=\overline{\Pos(A,C)}$ and let $\EF_A$ be the closed cone generated by physical effects on $A$. These cones allow arbitrary nonnegative rescaling. Sequential and parallel composition preserve them by bilinearity and continuity. An element of $\Q(A,C)$ need not be an event of any instrument at its given scale.

\newpage
\begin{theorem}[Geometry from records on copies]\label{th:geo}
Assume $\LT$ and the marginal condition \eqref{eq:chord} on all systems. For each $\rho\in D_A$ suppose there is one $\eta_\rho\in\Ext_\rho(A)$ such that
\begin{equation}\label{eq:weak}
        \overline{\{(\id_A\otimes M)\eta_\rho:M\in\Pos(A,A)\}}=C_{AA}.
\end{equation}
Then the following conclusions hold.
\begin{enumerate}
\item Each $C_A$ is a finite direct sum of complex positive semidefinite matrix cones, and $\EF_A=C_A^*$.
\item If each $A$ has at least one pure extension of an internal marginal on some auxiliary, possibly depending on $A$, each sum has a single summand. One can choose compatible quantum coordinates, and $\Q(A,A)$ is the full cone of completely positive maps.
\end{enumerate}
\end{theorem}

A sufficient condition for \eqref{eq:weak} is the ability to generate every extension of $\rho$ from $\eta_\rho$ by conditioning and limits. More precisely, for an arbitrary target $\tau\in\Ext_\rho(C)$ one permits events $M_j:A\to C$ with $p_j=u_{AC}J_{\eta_\rho,C}(M_j)>0$ and $J_{\eta_\rho,C}(M_j)/p_j\to\tau$. Use the two terms \eqref{eq:pad} in \eqref{eq:tag}, read the first flag and rescale by $1/(s p_j)$. This proves \eqref{eq:weak} even if $p_j\to0$. The exact hypothesis of Lemma~\ref{lem:conemap} is another sufficient condition.

\subsection{An orbit in the dual cone}

The transport in \cite[Appendix~A, Proposition~29]{qr1} acts on the state cone starting from pure self-purifications throughout the interior. Here we construct transport on the dual using \eqref{eq:weak} at the tested points alone.

Write $L_\rho=L_{\eta_\rho}$. The range of $L_\rho$ contains every positive vector on $A$, by \eqref{eq:weak} applied to $x\otimes\gamma$ followed by discarding the second factor. The range is closed, so $L_\rho$ is onto and hence invertible. In particular $J_{\eta_\rho,A}$ is a linear isomorphism. We can now take the limits of the maps themselves in \eqref{eq:weak}, obtaining
\begin{equation}\label{eq:iso}
 J_{\eta_\rho,A}(\Q(A,A))=C_{AA},\qquad
                       L_\rho^{-1} C_A=\EF_A .
\end{equation}
For the second equality use $x\otimes\gamma$ again and compose the map with the unit. The converse inclusion follows from positivity of physical conditionals and passage to limits. This reasoning does not require general linear images of closed cones to be closed.

Consider the group
\[
 G_A=\{g\in\mathrm{GL}(V_A):g,g^{-1}\in\Q(A,A)\}.
\]
It is closed relative to $\mathrm{GL}(V_A)$, preserves $C_A$ in both directions, contains all positive scalars and acts on each $C_{AB}$ by $g\otimes\id_B$. For $\rho,\sigma\in D_A$ the unique map taking $\eta_\rho$ to $\eta_\sigma$ on the second side satisfies
\begin{equation}\label{eq:transport}
 g_{\rho\sigma}^*=L_\rho^{-1}L_\sigma,\qquad
             g_{\rho\sigma}^*u_A=L_\rho^{-1}\sigma .
\end{equation}
By \eqref{eq:iso} this map lies in $\Q(A,A)$. The map obtained by interchanging the two marginals is its inverse. Consequently $L_\rho^{-1}D_A$ lies in the orbit $\mathcal O=\{g^*u_A:g\in G_A\}$.

\begin{lemma}[Interior orbit criterion]\label{lem:orbit}
The orbit $\mathcal O$ is a relatively closed embedded submanifold of $\intt C_A^*$. Under \eqref{eq:chord} it equals that whole interior.
\end{lemma}
\begin{proof}
Suppose $g_m^*u_A$ converges to an interior functional. Compactness of the base gives constants $0<a<b$ such that
\[
            a u_A\le g_m^*u_A\le b u_A,\qquad
                        (g_m^{-1})^*u_A\le a^{-1}u_A .
\]
Evaluating on a normalized basis bounds the images under $g_m$ and $g_m^{-1}$ in compact sets of positive vectors. A common subsequence converges to mutually inverse maps in $\Q(A,A)$. This proves relative closedness and compactness of the preimage of each compact subset of the dual interior.

For clarity, the closed subgroup theorem gives $G_A$ a matrix Lie group structure. The stabilizer of $u_A$ is closed. For $F(g)=g^*u_A$ one has $dF_g(Xg)=g^*X^*u_A$ for every Lie algebra element $X$. Its rank is constant. The orbit map on the quotient by this stabilizer (identify $g$ with $kg$ for stabilizer elements $k$) is an injective immersion by the constant rank theorem. The compactness just proved makes the induced map proper, hence an embedding. 

For $n_A=1$ scaling alone suffices. Suppose $n_A>1$ and fix $\rho\in D_A$. By \eqref{eq:iso}, $L_\rho^{-1}$ sends $\intt C_A$ into $\intt C_A^*$, since it is invertible and maps $C_A$ into $C_A^*$. Thus $w=L_\rho^{-1}r$ is in $\mathcal O$ by relative closedness, with $r$ from \eqref{eq:chord}. For an embedded differentiable submanifold every limiting direction of chords with both endpoints tending to $w$ belongs to the tangent space at $w$. In a local graph over the tangent space the derivative of the normal part tends to zero, so the mean-value estimate gives this assertion even when the chords are very short.

Now $T_w\mathcal O$ contains $L_\rho^{-1}v_j$ for every $j$, by \eqref{eq:transport}. It also contains $w$ by positive scaling. These vectors span $V_A^*$ since $u_A(r)=1$. The orbit is open at $w$ and hence at every point. Connectedness of the dual interior completes the proof.
\end{proof}

For an open patch in $\overline{D_A}$, relative closedness, \eqref{eq:transport} and scaling already give an open subset of the orbit. Translates finish the argument. Neither proof requires continuous choices of records.

\subsection{Classification and the exclusion of classical sectors}

\begin{proof}[Proof of Theorem~\ref{th:geo}]
The orbit lies in $\EF_A$ because $u_A$ is an effect and $g$ is a limit of rescaled events. The cone is closed, so Lemma~\ref{lem:orbit} gives $\EF_A=C_A^*$. Transitivity on the dual interior implies transitivity on the primal interior by \cite[Lemma~7]{qr1}. This holds for every system, in particular $AA$. Each product of mathematical dual functionals on $A,B$ is positive on $C_{AB}$ by approximation with rescaled effects.

We use the following classification result \cite[Theorem~16]{qr1}. A proper cone is a direct sum of complex matrix cones if it has a homogeneous tensor square invariant under exchange, containing products of positive vectors and positive on products of dual rows, and a transitive group on its interior acting by automorphisms on the first factor of that square. Here \eqref{eq:tensor} identifies the ambient space of the square, the group is $G_A$ and parallel composition supplies both the action and its inverse. All the hypotheses have thus been verified. This proves part~1.

\emph{Projections onto summands.}
Fix one summand of $C_A$ and denote its linear projection by $P$. The pure states in any block form a connected spanning set for that block. These sets are precisely the connected components of the pure states. Normalizing the action on rays shows that every cone automorphism permutes the blocks. Let $H$ be the kernel of this finite permutation action in $G_A$. It is a closed subgroup of finite index. Each $H$-orbit in the dual interior is relatively closed by the same compactness proof as above, replacing $u_A$ by any fixed interior functional. The dual interior is a finite disjoint union of such orbits by transitivity of $G_A$. Connectedness leaves just one.

For $0<t<1$ put $D_t=P+t(\id_A-P)$. Choose $g_t\in H$ with $u_Ag_t=u_AD_t$. The maps $h_t=g_tD_t^{-1}$ are base automorphisms commuting with $P$. No availability of $D_t$ is assumed. Along a sequence $t\downarrow0$ we have $h_t\to h$ by compactness. Then
\[
                g_t=h_tD_t\longrightarrow hP\in\Q(A,A).
\]
Since $hP=Ph$, we have $(hP)^k=h^k P$ for $k\ge1$. A subsequence converges to $P$ by compact recurrence, as in the projection argument in \cite[proof of Lemma~8]{qr3}. This puts $P$ in $\Q(A,A)$.

Apply all these projections on the first side of a pure extension with internal marginal. The results are positive and sum to the original state. Their first marginals are the components of an internal vector, all nonzero. If there were two summands, these marginals could not all be proportional. This contradicts purity.

\emph{Products and maps.}
A strictly positive functional on a full matrix cone has the form $\Tr(H\,\cdot)$ with $H>0$. Congruence by $H^{1/2}$ makes it the trace. Local tomography, product purity and positivity of products of dual rows were established above. The product representation lemma \cite[Lemma~25]{qr1} therefore supplies simultaneous compatible complex coordinates. Write $S_X$ for a local coordinate map and $D_{XY}$ for joint coordinates after absorbing the output unitary so that products have ordinary tensor coordinates. For an event $T:Y\to Z$, product spanning gives
\[
 D_{XZ}(\id_X\otimes T)D_{XY}^{-1}
       =\id\otimes(S_Z T S_Y^{-1}).
\]
These are coordinate choices, with no availability assumption on the unitaries. Taking $X=Y$ with a maximally entangled input gives a positive Choi matrix. The complex-linear extension of the map on Hermitian matrices is completely positive \cite{choi}. Conversely, if $M$ is completely positive on $A$, then $J_{\eta_\rho,A}(M)$ is positive, so \eqref{eq:iso} gives $M\in\Q(A,A)$. This proves part~2.
\end{proof}

\section{Recovering instruments at their prescribed weights}\label{sec:finish}

\begin{lemma}[From channels on each system to all instruments]\label{lem:all}
Suppose the coordinates are compatible and fully quantum, with every quantum channel $X\to X$ physical on each $X$. Then every finite quantum instrument between any two available systems is physical.
\end{lemma}
\begin{proof}
Absorb the output unitaries for the chosen grouping into its tensor coordinates. Discarding then agrees with partial trace on products, hence everywhere by product spanning. Fix an instrument $(M_i:A\to C)_{i=1}^r$. On a register $K$ of sufficiently many flag systems choose perfectly distinguishable states $\gamma_i$ with a physical readout. For a normalized state $\alpha$ of $A$, consider the channel on $X=ACK$ given by
\begin{equation}\label{eq:embed}
 \Lambda(Y)=\sum_{i=1}^r
       \alpha\otimes M_i(\Tr_{CK} Y)\otimes\gamma_i .
\end{equation}
This is a mathematical completely positive trace-preserving map, hence physical by hypothesis. Supply fixed blanks on $CK$, apply $\Lambda$, discard $A$ and read $K$. The resulting events are exactly the $M_i$, also with any reference present. Conversely, any completely positive trace-nonincreasing map $M$ is part of a quantum instrument by adding the event $x\mapsto(\Tr x-\Tr M(x))\gamma$ for a fixed output state $\gamma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Choose a maximizing record $\eta_\rho$ separately at each tested marginal. Proposition~\ref{prop:select} gives purity, and Lemma~\ref{lem:conemap} gives \eqref{eq:weak}. Theorem~\ref{th:geo} supplies compatible complex coordinates.

For each $A$ fix just one tested marginal. For every quantum channel $M:A\to A$, $J_{\eta_\rho,A}(M)\in\Ext_\rho(A)$. The last assertion of Lemma~\ref{lem:conemap} gives the channel at unit weight. Lemma~\ref{lem:all} now implements arbitrary finite instruments. Complete positivity and normalization exclude any further lists. No closure is used in \eqref{eq:embed}.

Conversely, in quantum theory take an eigenbasis for a $d$-dimensional $\rho$ and put
\[
      \ket{\psi_\rho}=\sum_{j=1}^d\sqrt{\lambda_j}\ket{j}\otimes\ket{j},
      \qquad \rho=\sum_j\lambda_j\ket j\bra j .
\]
Given $\tau\in\Ext_\rho(C)$ let $P$ project onto $\ker\rho$. Since $\tau\ge0$ and $\Tr[(P\otimes I_C)\tau]=0$, it is supported on $\operatorname{supp}\rho\otimes\HS_C$. On this subspace form
\begin{equation}\label{eq:choi}
                (\rho^{-1/2}\otimes I_C)\tau(\rho^{-1/2}\otimes I_C).
\end{equation}
Its trace over $C$ is the support identity. It is therefore the unnormalized Choi matrix of a channel from the paired Schmidt support to $C$. The support need not be an available system. Extend to the whole copy by deleting cross terms and sending the complementary block to its trace times a fixed state. Applying the channel to the second side of $\ket{\psi_\rho}$ produces $\tau$. For a labelled request one applies the same construction to \eqref{eq:tag} and reads the flag. This proves $\Dec$. Changing the Schmidt basis covers every pure record on a copy, hence every tested maximizer by Proposition~\ref{prop:select}. The construction includes boundary states.

A refinement of the identity splits its rank-one Choi matrix, proving $\NI$. Finally, a channel $T$ onto the density matrices has an affine inverse carrying pure states to pure states. Choose preimages of an orthonormal basis of pure outputs. The adjoint of the basis measurement under $T$ perfectly distinguishes the preimages, so they form another orthonormal basis. In these input and output bases every Kraus matrix is diagonal, since each basis output has rank one. The columns of Kraus coefficients have norm one. Since $T$ sends every equal superposition of two basis vectors to a pure state, the corresponding two columns have inner product of modulus one. Equality in Cauchy--Schwarz makes all columns proportional. Thus $T$ is a unitary conjugation, proving $\Inv$. The one-dimensional case is immediate.
\end{proof}

\begin{corollary}[An unrestricted second request]\label{cor:full}
Assume $\LT,\NI,\Inv$ and \eqref{eq:chord} on all systems. The following are equivalent.
\begin{enumerate}
 \item The two requests in \eqref{eq:decode} are feasible.
 \item For every tested $\rho$, any $\sigma\in\Ext_\rho(A)$ and any $\tau\in\Ext_\rho(C)$, with arbitrary $C$, have a common record in $\Ext_\rho(A)$ from which either can be obtained by a channel.
 \item Every state of every system has a pure record on a copy from which all its extensions can be obtained by channels.
\end{enumerate}
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:main} and \eqref{eq:choi} for $1\Rightarrow3$. Then $3\Rightarrow2$ is immediate, and \eqref{eq:tag} gives $2\Rightarrow1$.
\end{proof}

\subsection{An exact statement about approximation}

Close each set of ordered instrument lists at fixed types and labels by entrywise convergence on a normalized basis. Binary branches converge jointly. Write $\Dec^{\rm cl}$ for \eqref{eq:decode} with a channel and an instrument in these closures, and $\NI^{\rm cl}$ for the restriction $\NI$ tested on every binary instrument in closure with sum equal to the identity.

\begin{corollary}[Approximate decoding]\label{cor:cl}
Under $\LT$ and \eqref{eq:chord} on all systems, $\Dec^{\rm cl}$ and $\NI^{\rm cl}$ are together equivalent to compatible quantum state spaces with every finite quantum instrument in operational closure. No separate inverse hypothesis is needed in this statement.
\end{corollary}
\begin{proof}
Closure preserves state bases and \eqref{eq:tensor}. Circuit operations, including conditioning and coarse-graining, are continuous on finite lists. Thus the closures form a theory satisfying $\LT$ and, by recurrence, $\Inv$. Apply Theorem~\ref{th:main}.

Simultaneous approximation allows the common record to vary. The fibre is compact and events take a normalized basis into the compact set of positive vectors of mass at most one. A common subsequence yields $\Dec^{\rm cl}$. Conversely, approximate the lists with the limiting record fixed.
\end{proof}

\section{What the identity test and the marginal set exclude}\label{sec:range}

\subsection{A classical record can be greatest and mixed}
In finite classical probability with all stochastic operations, the copying extension \cite[discussion after Proposition~13]{complete}
\[
                     \eta_\rho=\sum_j\rho_j e_j\otimes e_j
\]
decodes every extension by sampling the conditional distribution given $j$. A labelled extension can be obtained in exactly the same way. Surjective channels are permutations. Yet for an internal distribution on at least two points the record is mixed. The identity admits the two diagonal projections associated to a nontrivial partition as an instrument. Their probabilities depend on the input, in violation of $\NI$. Thus pairwise decoding throughout the interior does not in itself imply purity.

\subsection{Why a spanning family of marginals does not suffice}

A spanning counterexample is already implicit in the separable model of \cite[Proposition~16]{qr10}. There the two parts of a register are quantum and all separable Choi lists with trace-preserving sum are allowed. For full-rank products across those parts, the local filters in \eqref{eq:choi} preserve separability, giving deterministic generation from the product of the two purifications. Such products span and are internal, as follows from the same spanning-average argument used below.

We show a separation with just one elementary qubit type and unrestricted two-qubit states. The four-index pairings occur in the study of bi-entangling gates \cite[Eq.~(2)]{bi}. For a general link-product criterion for Choi-defined channels see \cite[Theorem~3]{choifree}. We specify whole instruments on all registers and determine exactly which internal marginals pass the test.

\begin{proposition}[Universal records for product marginals]\label{prop:matching}
There is a theory on qubit registers satisfying $\LT,\NI,\Inv$ with closed instrument sets. Every product of full-rank one-qubit states has a pure record on a copy that deterministically generates every allowed extension. On each register these products span the state space and are precisely the internal marginals satisfying $\Dec$. The one- and two-qubit cones are unrestricted. The three-qubit cone is not order-isomorphic to a full complex matrix cone.
\end{proposition}
\begin{proof}
Let $K_n$ be the cone generated by projectors onto $n$-qubit vectors factoring into singletons and pairs, with all partitions allowed. Its base of $2$-producible states \cite{depth} is the convex hull of a compact set. Take $K_0=\R_+$. Product projectors span the Hermitian space.

For a map $M:m\to n$ use the unnormalized Choi matrix
\[
                  \Ch(M)=\sum_{i,j}\ket i\bra j\otimes M(\ket i\bra j).
\]
Allow all lists with $\Ch(M_i)\in K_{m+n}$ and trace-preserving sum. These are completely positive maps, and the prescribed preparations are precisely the trace-one bases. Identities and wire permutations use products of Bell pairs. The trace effect is allowed, as are all single-qubit projective measurements. A computational basis supplies the flags.

\emph{Closure under circuits.}
Choi matrices compose by contraction with Bell bras on connected wires and the conjugate contraction on the other side. On a product of generating vectors draw an edge for each pair and for each Bell contraction. Every index has degree at most two. A component is a path, a cycle or an isolated vertex. An open index has no Bell edge, so at most two open indices remain per component. The resulting vector is zero or factors over sets of at most two open qubits. Linearity gives closure of the cones under composition. Tensor products and permutations preserve the defining partitions. Normalization of lists is preserved under conditioning and coarse-graining. Thus the rule defines a causal theory. Product preparations and tests separate all linear coordinates, giving $\LT$.

The identity has rank-one Choi matrix, hence $\NI$. Fixed instrument sets are closed by the cone conditions. The compact recurrence argument gives $\Inv$.

\emph{Generation at product states.}
The maximally mixed state is internal since it is the uniform mean of the spanning products of the six one-qubit Pauli eigenprojectors. An invertible tensor product of one-qubit filters and its inverse preserve the matching cones by congruence. Consequently every full-rank product $\rho$ is internal. Such products span, since full-rank one-qubit states span and tensor products of bases form a basis.

In the product computational basis put $\ket{\Omega}=\sum_j\ket j\otimes\ket j$ on two copies. The vector $(\sqrt{\rho}\otimes I)\ket{\Omega}$ is normalized and factors into pairs across the copies. Its projector is pure and allowed. For any allowed extension $\tau$ of $\rho$, the operator in \eqref{eq:choi} lies in the appropriate matching cone by the local filter property. It gives an actual channel by the Choi rule, with the same contraction formula in the computational basis. For a labelled request, applying the same filter to $z_0,z_1$ gives two Choi matrices in $K_{2n}$ whose sum has output partial trace $I$. This proves joint availability and $\Dec$.

\emph{Necessity of a product.}
An internal $\rho$ is positive definite, since one can subtract a small multiple of the identity within $K_n$. If $\Dec$ holds, Proposition~\ref{prop:select} gives a pure record on the double. Every extreme point of the base of $K_{2n}$ is a generating projector by compactness of the generating family. With $k$ pairs crossing the cut its marginal rank is at most $2^k$, the bound on Schmidt rank. Rank $2^n$ forces $k=n$. All qubits are therefore paired across the cut and the marginal is a product. The empty register is immediate.

\emph{A two-dimensional face.}
On three qubits consider the face of positive operators supported on
$\lin_{\C}\{\ket{000},\ket{111}\}$. Intersect it with $K_3$. Any vector in this span with both coefficients nonzero has Schmidt rank two across every single-qubit cut. It cannot be a product of a singleton and a pair. Since every positive summand of an operator supported on the span is supported there too, the intersection is exactly the cone generated by the two endpoint projectors. It is a face of $K_3$ of real dimension two. Every face of a full complex positive semidefinite cone is a support face of real dimension $s^2$ for some integer $s$. An order isomorphism is impossible.
\end{proof}

For example, a full-rank correlated two-qubit state already fails $\Dec$. To see why the spanning set misses \eqref{eq:chord}, let $d=(a\otimes b-c\otimes e)/\|a\otimes b-c\otimes e\|$ for normalized factors. Then
\[
          d=(\Tr_2 d)\otimes b+c\otimes(\Tr_1 d).
\]
As the products approach a common product, their factors converge by partial trace. The chord limits therefore lie in a six-dimensional tangent space, whereas fifteen independent directions are needed.

\section{How much does the choice of the record system matter?}\label{sec:size}

For this section allow a different system $B_A$ in place of the second copy in the \emph{common} record. Keep the requested outputs unchanged. Thus the decoders in \eqref{eq:decode} go from $B_A$ to $A$. The modified requirement follows if some state on $AB_A$ generates every extension of $\rho$ for every target type. We call such a record universal. Both constructions below supply universal records.

\subsection{A sharp cost for simplex state spaces}

Simplex state spaces can coexist with no information without disturbance in restricted operational theories \cite{mct,minimal}. The issue here is the size of a register that still supports deterministic generation. We use $n_B$ for the real dimension including the normalization coordinate.

\begin{theorem}[An additive dimension gap]\label{th:plus}
\leavevmode
\begin{enumerate}
\item Assume $\LT$ and $\NI$. Let $\Omega_A$ be a simplex with $N>1$ vertices. Suppose that for one fixed type $B$, every internal $\rho$ on $A$ has a record on $AB$ from which all its extensions, with arbitrary output systems, can be obtained by channels on $B$. Then $n_B\ge N+1$.
\item There is a theory satisfying $\LT,\NI,\Inv$ with closed instrument sets and simplex state spaces attaining $n_B=N+1$ for every nontrivial $A$, even for generation at all marginals. In this theory, at any one internal marginal, no type of dimension at most $N$ suffices even for the modified pairwise test.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{The general bound.}
Write $e_i$ for the vertices and $\rho=\sum_i\rho_i e_i$ with every $\rho_i>0$. By \eqref{eq:tensor} a universal record has the unique expansion
\[
             \omega=\sum_{i=1}^N\rho_i e_i\otimes b_i,\qquad u_B(b_i)=1.
\]
We do not assume $b_i\in C_B$. The coordinate functionals of a simplex need not be physical effects. However, for every physical effect $f$ on $B$, the conditional vector $\sum_i\rho_i f(b_i)e_i$ belongs to $C_A$. Hence $f(b_i)\ge0$ for every $i$.

Request the extension $\sum_i\rho_i e_i\otimes\gamma_i$ with perfectly distinguishable flags. The decoding channel followed by their measurement gives a measurement $(p_j)$ on $B$. Comparing coefficients gives $p_j(b_i)=\delta_{ij}$. Thus $n_B\ge N$. Suppose equality holds. The $b_i$ are then a basis and the cone generated by physical effects on $B$ is precisely $\operatorname{cone}\{p_j\}$, since $f=\sum_j f(b_j)p_j$.

Repeat the argument at any other internal marginal with any universal record. The resulting measurement generates the same simplicial cone. Its elements are on the same extreme rays, and their sum $u_B$ fixes their scales. Thus its dual basis is a permutation of the fixed $b_i$.

\emph{From formal rows to physical states.}
For each permutation $\pi$ set
\[
 \omega_\pi(x)=\sum_i x_i e_i\otimes b_{\pi(i)},\qquad
 U_\pi=\{x\in\Omega_A^\circ:\omega_\pi(x)\in\Omega_{AB}\}.
\]
Here $x=\sum_i x_i e_i$. These sets form a finite relatively closed cover of the interior. Membership requires only that the displayed state exist. If $x\in U_\pi\cap U_\sigma$, a universal record at $x$ decodes both displayed states. As its rows are a permutation of the $b_i$ and $x_i>0$, the two channels permute that basis. Their inverses are physical by finite order. Composing one with the inverse of the other gives a reversible map taking $b_{\pi(i)}$ to $b_{\sigma(i)}$ for every $i$. It works at every marginal, so $U_\pi=U_\sigma$.

The distinct nonempty sets are disjoint. By connectedness one of them covers the entire interior. Fix its permutation, let $x$ tend to each vertex, and discard $A$. Closedness of the state base gives $b_j\in\Omega_B$ for all $j$. Measuring $(p_j)$ and preparing $b_j$ now gives an instrument summing to $\id_B$ since $\sum_j b_jp_j=\id_B$. Separating the first outcome from the rest violates $\NI$ on $B$. This proves part~1 without a closure assumption on channels.

\newpage
\noindent\emph{A model attaining the bound.} Include one elementary system for each alphabet size $s\ge3$. Registers are finite lists of these types and have the full simplex on strings. On one symbol allow a noisy readout with column-stochastic matrix
\begin{equation}\label{eq:noise}
 K_s=\left[
 e_1\ \cdots\ e_{s-2}\quad
 \frac{e_{s-1}+e_s}{2}\quad
 \frac{(1,\ldots,1,2)^{\mathsf T}}{s+1}
 \right] .
\end{equation}
The lower right block gives $\det K_s=1/(2(s+1))$, so $K_s$ is invertible. Each row is supported on at least two inputs. The first $s-1$ symbols have disjoint output supports, giving in particular two distinguishable flags. The last symbol can produce every readout. Write $K_A$ for the tensor product over a register, using the scalar $1$ for the empty list.

\emph{Events.}
Choose a partial matching of input positions to output positions of the same alphabet size. Matched symbols pass unchanged. On the remaining inputs use their product noisy readout, followed by any nonnegative matrix from the readout strings to the unmatched outputs. After reordering positions, the resulting matrix has the form
\begin{equation}\label{eq:route}
                       I_{\rm matched}\otimes (H K_{\rm rest}),
                       \qquad H\ge0\quad\hbox{entrywise}.
\end{equation}
Take finite sums over such choices as the event cone, allowing ordered lists whose sum is stochastic. This prescription includes all preparations, permutation of wires and discarding.

For closure under composition, follow each matched input through two consecutive routings. It reaches the final output unchanged or encounters its first readout at the second step. All inputs already read at the first step enter the composite only through their readings. Intermediate generated symbols can be summed out together with any readings made on them, leaving a nonnegative matrix of the form $H$ in \eqref{eq:route}. This proves closure for terms and hence for sums. Parallel use and conditioning preserve the rules. Fixed cones are finitely generated, so instrument sets are closed. Invertibility of $K_A$ gives separating tests and $\LT$. Surjective channels permute simplex vertices and have inverses given by nonnegative powers.

\emph{Identity refinements.}
Each component of an event dominated entrywise by the identity must be diagonal. A nonzero term in \eqref{eq:route} with an unmatched input cannot be diagonal. Choose a positive coefficient of $H$ and fix the readout string at that coefficient. Vary the unmatched input at one position between two symbols compatible with its specified reading, holding the other inputs fixed. The same output string has positive weight for both different inputs. If all inputs are matched in an endomorphism, the term is a nonnegative multiple of a permutation of positions. This can be diagonal only for the identity permutation. Hence every actual refinement of the identity is scalar.

\emph{Capacity and attainment.}
A measurement on a register $B$ is of the form $H K_B$ with $H$ stochastic. Indeed there are no matched outputs, and normalization together with invertibility forces the columns of $H$ to sum to one. It follows that the maximum number of perfectly distinguishable preparations is
\begin{equation}\label{eq:capacity}
                    c(B)=\prod_{s\ {\rm in\ the\ list}\ B}(s-1),
\end{equation}
counting repeated positions. The lower bound uses the first $s-1$ symbols at each position. For the upper bound replace every last symbol by the first in a string. Two strings with the same replacement have overlapping readout supports. For distinguishable mixtures one may select a single string in the support of each, since each such string must give the same certain answer. This proves \eqref{eq:capacity}.

Write $N=n_A$, the number of strings on $A$. The elementary alphabet of size $N+1$ stores the $N$ strings as distinguishable symbols. Correlate each input string with its label according to $\rho$. Reading the label and sampling the desired conditional law generates every extension, including arbitrary choices on zero-weight strings.

The distinction between the two quantifiers in the theorem matters. Part~1 keeps $B$ fixed throughout the interior and requests arbitrary extensions. In this model one pair at a single internal marginal already rules out every smaller register.

\emph{The lower bound for a pair of requests.}
Let $A$ be nontrivial and $\rho$ internal. Request $\sigma=\sum_j\rho_j e_j\otimes e_j$ and the splitting of $\sigma$ into two blocks defined by a nontrivial partition of the strings. If $\omega$ on $AB$ works, its rows $\beta_j=\omega(j,\cdot)/\rho_j$ are probability vectors in this full joint simplex. No physical readout on $A$ is needed. The first decoder satisfies $T\beta_j=e_j$. Each vertex must occur as a column of $T$. If $n_B\le N$, equality follows and $T$ is a permutation matrix.

Each nonzero routing term of $T$ must be supported on the graph of that bijection. An unmatched input would give the same output for two inputs by the readout argument above. All inputs are therefore matched. Equality of dimensions leaves no unmatched output, so $T$ is a permutation of wires with a physical inverse. Composing the second decoder with $T^{-1}$ now gives the two diagonal projections of the partition, since their actions on every $e_j$ are fixed by $\rho_j>0$. This contradicts $\NI$.
\end{proof}

\paragraph{Why the identity condition in closure matters.}
A variation of this example separates $\NI$ from $\NI^{\rm cl}$. At each unmatched position allow any
\[
                     K_{s,\epsilon}=(1-\epsilon)I+\epsilon K_s,
                       \qquad 0<\epsilon\le1,
\]
using finite sums as before. Every row still admits two inputs, so the proof of $\NI$ applies. Composition just retains the parameter used for the first readout of each original input. Permutations again give $\Inv$. Every ordinary classical instrument is now in closure, by taking the same noisy readout before its entire list and letting $\epsilon$ decrease to zero. The diagonal classical record passes $\Dec^{\rm cl}$ on a copy for every state, yet the classical refinement in Section~\ref{sec:range} violates $\NI^{\rm cl}$. Actual nondisturbance in the sense of $\NI$ would therefore be insufficient in Corollary~\ref{cor:cl}.

\subsection{The same dimension need not give the same physical type}

The general obstruction already follows from Nakahira's counterexample \cite[Appendix~G.2, Eq.~(35)]{nakahira}. For a system of Hilbert dimension $m$ his designated primitive system $C_m$ has a full positive effect cone. The adjoint condition there therefore allows every quantum channel from $C_m$ to any target. A Schmidt purification with this side generates all extensions at equal real dimension, while composite effects can be restricted. The identity has rank-one Choi matrix and the lists are closed, giving $\NI$ and $\Inv$. The following construction uses only two elementary qubit types and obstructs noiseless transfer already between them.

\begin{proposition}[Two types of qubit]\label{prop:colour}
There is a theory satisfying $\LT,\NI,\Inv$ with full quantum states on qubit registers and closed instrument sets in which $n_{B_A}=n_A$ suffices for deterministic generation of every extension of every marginal, yet every channel from one elementary type $W$ to the other type $G$ is entanglement breaking.
\end{proposition}
\begin{proof}
Take two elementary qubit types $G,W$ and their finite products, with full quantum states. A $G$ input allows arbitrary quantum processing. A $W$ input can be routed unchanged to a $W$ output or contracted against effects from a fixed generating family. Use the six effects $E_{j,\pm}=(I\pm\sigma_j)/6$ of the informationally complete Pauli measurement.

Precisely, partially match the $W$ inputs to distinct $W$ outputs and use the identity on those pairs. On the remaining $W$ inputs write $E_y$ for a product of the specified effects. The map on the remaining register is of the form
\begin{equation}\label{eq:weakwire}
            Z\longmapsto\sum_y H_y\bigl(\Tr_{W}[(E_y\otimes I)Z]\bigr),
\end{equation}
where the trace is over the unmatched $W$ inputs and the $H_y$ are arbitrary completely positive maps on the $G$ inputs to all remaining outputs. With empty input sets we use the scalar convention. Take the cone of sums of these terms over matchings and allow lists with trace-preserving sum. Normalization is imposed on the list as a whole. For example, tripling the two effects of one Pauli basis and omitting the other four gives an allowed sharp measurement.

For two successive terms, let $a,b$ label the original $W$ inputs contracted at the first and second steps, respectively. Among the $W$ wires generated at the first step, let $P$ pass through the second and let $M$ be contracted with effect $E_c$. Up to reordering, the residual map for the original effects $a,b$ is
\[
 \sum_c (\id_P\otimes H^{(2)}_{b,c})\circ D_c\circ H^{(1)}_a,\qquad
 D_c(Z)=\Tr_M[(\sqrt{E_c}\otimes I)Z(\sqrt{E_c}\otimes I)] .
\]
This map is completely positive. The identity holds on arbitrary inputs by linearity, including inputs entangled with surviving wires. Parallel closure is immediate.

Each Choi matrix in the cone is a sum over finitely many matchings and labels of tensor products of fixed Bell operators on routed pairs, $E_y^{\mathsf T}$ on measured inputs and positive Choi matrices of the $H_y$, up to reordering. All fixed factors are nonzero and positive. For a converging sequence the total trace bounds each positive summand and hence each corresponding variable Choi matrix. A common subsequence proves closedness.

Rank one of the identity's Choi matrix gives $\NI$, and recurrence gives $\Inv$. The fixed measurement spans the local dual space, so product tests separate states and $\LT$ holds. All preparations are allowed. A $G$ qubit supplies the flags. If $A$ contains $m$ wires, choose $B_A=G^{\otimes m}$. A quantum purification on $AB_A$ has unrestricted decoding channels from $B_A$, as required. However, every channel from one $W$ to one $G$ has the measure-and-prepare form \eqref{eq:weakwire}. Its action on half a Bell pair gives a separable state, so even a noiseless transfer of the qubit to $G$ is impossible.
\end{proof}

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Record system & Marginal set & What the test permits\\
\midrule
Copy (Theorem~\ref{th:main}) & Independent directions & Full quantum theory only\\
Copy (Proposition~\ref{prop:matching}) & Full-rank products & Restricted state cones\\
$n_A+1$ dimensions (Theorem~\ref{th:plus}) & All states & Classical simplices\\
$n_A$ dimensions (Proposition~\ref{prop:colour}) & All states & Restricted channels\\
\bottomrule
\end{tabular}

\smallskip
All four cases assume $\LT$, $\NI$ and $\Inv$. Dimensions are real vector-space dimensions.
\end{center}

\section{Conclusion}

Pairwise decoding suffices because a channel cannot increase the volume of a state space. A record of maximum correlation determinant can be recovered from a competing record only by a surjective decoder. A physical inverse then makes the maximizing record independent of the requests. At that record, every binary positive splitting is implemented by an actual refinement of the identity. The inability to learn the input in such a refinement is exactly what forces purity.

The two remaining steps have different requirements. Independent limiting directions of the tested marginals supply the transitivity needed for the geometry. The weights in a physical labelled request supply the normalization needed for the operations. The simplex bound isolates a memory cost. Under $\LT$ and $\NI$, one fixed register type serving all internal marginals universally must have at least one more real dimension than the simplex state span. Even when the dimensions agree for quantum states, the types can have different decoding operations.

\end{document}